\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=24.5mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,array}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={CF Dependence P16},pdfsubject={DOI: 10.5281/zenodo.23355709},pdfkeywords={CF Dependence, P16, 10.5281/zenodo.23355709}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\calO}{\mathcal O}

\title[Query-relative Walsh compression]{Query-Relative Walsh Compression: Sharp Punctured Norms and Signed Bent-Orbit Recovery}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{ORCID: 0009-0000-4230-4414.}
\thanks{Zenodo DOI: \href{https://doi.org/10.5281/zenodo.23355709}{10.5281/zenodo.23355709}.}
\date{13 October 2026}
\begin{document}
\begin{abstract}
We study two query-dependent compressions of a Walsh spectrum on $\mathbb F_2^m$.  The first asks for the sharp comparison between total variation and a punctured Walsh $L^p$ norm.  We derive the exact Walsh--TV duality formula, obtain the universal answer for $1\le p\le2$, and give analytic sharp formulas in every exponent $2\le p\le\infty$ for $m\le5$.  The five-bit proof uses eight intrinsic four-bit spectral shapes, a single support-overlap estimate, an affine obstruction for the exceptional pair, and a congruence-sensitive interpolation valid for the whole interval of exponents.  The endpoint $160$ and the finite spectral catalogues have classical antecedents; the publication claim is the self-contained punctured-norm argument and its continuous-exponent synthesis, not a first enumeration of Boolean spectra.  In every even dimension, quadratic bent signs give lower bounds within a uniform relative factor of the Parseval upper bound, while exactness beyond the settled dimensions remains open.  The second query asks which element of a known quadratic bent translation/sign orbit generated sampled signed coefficients.  Exact recovery is equivalent to affine spanning, and the induced first-order Reed--Muller distance gives sharp sign-error, erasure, and Euclidean-noise thresholds.  The arbitrary-pair norm theorem gives an upper bound for characteristic-function dependence differences, but sharpness under the product-of-marginals constraint is not asserted.
In six bits, a congruence argument gives the sharp bent profile for $p\ge2.5590297\ldots$, whereas an explicit flipped bent sign improves on it for $2\le p<2.1269266\ldots$; the intermediate range remains open.
\end{abstract}
\maketitle

\section{The question and the proof route}
For finite Abelian groups a full Fourier table determines a measure.  But it is rarely necessary to retain all Fourier data to answer a particular question.  A \emph{value query} asks how large total variation can be under a prescribed spectral norm; an \emph{identity query} asks which member of a known extremal orbit produced the spectrum.  Absolute Walsh magnitudes can be sufficient for the first query and entirely uninformative for the second.  This is a concrete setting in which a compressed representation must always be matched to the question it is meant to answer.

Our route is to convert the value problem into a finite signed Walsh maximization, use affine spectral geometry to prove sharp small-dimensional norms, and explain what remains true in every even dimension.  We next divide the magnitude-invisible optimizer orbit by signed-frequency observations.  Those observations form an affine evaluation code, so rank and distance answer both exact recovery and robustness.  Each constant below has a direct source: Walsh inversion, Parseval energy, the flat amplitude of a bent spectrum, or the minimum distance of an affine code.

Put $G=\F_2^m$, $N=2^m$, and write $\chi_a(x)=(-1)^{a\cdot x}$.  We use the \emph{unnormalized} Walsh transform
\[
 \widehat f(a)=\sum_{x\in G}f(x)\chi_a(x),\qquad
 f(x)=\frac1N\sum_{a\in G}\widehat f(a)\chi_a(x).
\]
For two probability masses $P,Q$ on $G$, let $h=P-Q$ (so $\widehat h(0)=0$) and set
\[
 D_p(P,Q)=N^{-1/p}\Big(\sum_{a\ne0}|\widehat h(a)|^p\Big)^{1/p},\quad 1\le p<\infty,
 \qquad D_\infty(P,Q)=\max_{a\ne0}|\widehat h(a)|.
\]
Define the sharp norm comparison
\begin{equation}\label{eq:constant}
 \Lambda_{m,p}=\sup_{P\ne Q}\frac{\TV(P,Q)}{D_p(P,Q)},\qquad
 \TV(P,Q)=\frac12\sum_{x\in G}|P(x)-Q(x)|.
\end{equation}
This sharp comparison is for arbitrary pairs $P,Q$ of probability laws on $G$; it is not automatically a sharp dependence constant under the restriction $Q=\bigotimes_jP_j$.\par
The ratio is homogeneous in zero-mass signed differences, and every such difference becomes $P-Q$ after multiplying by a sufficiently small positive scalar and adding the uniform law to both distributions.  Consequently no linear-programming extremizer is excluded by positivity.

\subsection*{Prior work and the novelty boundary}
Walsh spectra of Boolean functions have a long history in logic design and coding theory.  Finite spectral classifications, including the five-variable case, predate this paper: see Hurst--Miller--Muzio~\cite{Hurst1985} and the corrections and extensions by Rice--Muzio--Anderson~\cite{Rice2011}.  We therefore do not claim a first classification of Boolean signs on five variables.  For six variables the affine classification of the cosets of $\mathrm{RM}(1,6)$~\cite{Maiorana1991} lists all absolute Walsh spectra, so $\Lambda_{6,p}$ is in principle a finite computation over that catalogue; Theorem~\ref{thm:sixbit-ray} gives an analytic proof on a ray of exponents without using it.  The contribution sought here is a self-contained \emph{analytic} extremal proof for the punctured Walsh $L^q$ norm over an entire real interval of exponents, without taking a finite spectrum catalogue as a proof.

At $p=\infty$, the full Walsh $\ell^1$ maximum is closely related to the classical \emph{excess} of a Hadamard matrix: for the fixed Sylvester matrix $H$, maximization over independent row and column signs gives
\[
 \max_{r,c\in\{\pm1\}^N} r^T H c=\max_{c\in\{\pm1\}^N}\|Hc\|_1.
\]
The distinction between this full norm and our \emph{punctured} norm must be maintained; general Hadamard matrices also need not be Sylvester matrices. In fact,
the maximal excess over \emph{all} Hadamard matrices of order 32 is 172,
whereas 160 is the Sylvester-equivalence-class maximum relevant here.
The order-32 value 172 is recorded by Farmakis--Kounias~\cite{FarmakisKounias1987}, with bounds developed further in~\cite{Kounias1988}; the restricted Sylvester-class endpoint 160 has the classical code-theoretic antecedent~\cite{BerlekampWelch1972}. For~\cite{Holzmann1998} the authors' correction note~\cite{HolzmannErrata} must be used: the matrices printed there for Classes~I and~III are not of maximum excess.
The five-variable coset classification underlying the latter distinction
already appears in Berlekamp--Welch~\cite{BerlekampWelch1972}.  Other structural results on spectral norms address small or approximately small norms and linear-invariance testing~\cite{Shpilka2017,Cheung2024,Datta2026}; they do not by themselves supply the sharp punctured constants proved below.  The recovery statements on a fixed bent orbit are instances of standard affine-evaluation-code geometry, for which~\cite{Abbe2021} is a modern reference.

\section{The finite spectral skeleton}
The first aim is to understand why a sharp constant is controlled by \emph{sign functions}, not by an opaque optimization over probability laws.

\begin{lemma}[Exact Walsh duality]\label{lem:dual}
For $1\le p\le\infty$, let $q$ be its conjugate exponent, with $q=\infty$ at $p=1$ and $q=1$ at $p=\infty$. Then
\begin{equation}\label{eq:dual}
 \boxed{\displaystyle
 \Lambda_{m,p}=\frac{N^{1/p-1}}2\max_{s:G\to\{\pm1\}}
 \left(\sum_{a\ne0}|\widehat s(a)|^q\right)^{1/q},}
\end{equation}
with the usual maximum norm when $q=\infty$.
\end{lemma}
\paragraph{Why the duality is exact.}
Walsh inversion translates spectral coefficients back to the physical signed measure.  The $\ell^1$ norm is tested by a sign vector $s$, and H\"older duality tests the coefficient cube or ball.  Neither relaxation loses an extremizer.
\begin{proof}
Let $H'$ consist of the nonconstant columns of the Sylvester Walsh matrix.  If $c=(\widehat h(a))_{a\ne0}$, then $h=N^{-1}H'c$.  Consequently
\[
 \TV(P,Q)=\frac1{2N}\|H'c\|_1
 =\frac1{2N}\max_{s\in\{\pm1\}^{N}}\langle H'^Ts,c\rangle.
\]
Interchanging two compact finite-dimensional maxima and maximizing over $\|c\|_p=1$ yields the $\ell^q$ norm of $H'^Ts$.  The factor $N^{1/p}$ comes from the normalization of $D_p$.  Scaling a zero-mass $h$ to the difference of probability masses proves exact attainability of the supremum.\end{proof}

\begin{corollary}[The dependence subclass]\label{cor:dependence}
Let $P$ be a probability law on $\mathbb F_2^m$ and let $Q=\bigotimes_{j=1}^mP_j$ be the product of its one-dimensional marginals.  Then
\[
 \operatorname{TV}(P,Q)\le \Lambda_{m,p}D_p(P,Q).
\]
The constant $\Lambda_{m,p}$ is sharp for arbitrary probability pairs, but this corollary does not assert sharpness on the constrained subclass $Q=\bigotimes_jP_j$.
\end{corollary}
\begin{proof}
The difference $P-Q$ has total mass zero, so Lemma~\ref{lem:dual} applies.  The positivity perturbation used for arbitrary signed differences need not preserve the nonlinear relation between a law and the product of its marginals; hence it supplies no reverse sharpness statement for this subclass.
\end{proof}

\begin{proposition}[Exact low-exponent regime]\label{prop:lowp}
For every $m\ge1$ and $1\le p\le2$,
\[\boxed{\Lambda_{m,p}=\frac12N^{1/p}.}\]
\end{proposition}
\paragraph{Why no dimension-specific enumeration is needed.}
On this range $q\ge2$, Parseval and monotonicity of finite $\ell^q$ norms already give the best bound, and a single nontrivial Walsh character attains it.
\begin{proof}
For every sign function $s$, Walsh Parseval gives
$\sum_a|\widehat s(a)|^2=N\sum_x|s(x)|^2=N^2$.
Hence $\|\widehat s|_{a\ne0}\|_q\le N$ for $q\ge2$.  A nontrivial character $s=\chi_b$ has exactly one nonzero Walsh coefficient, $\widehat s(b)=N$, with $b\ne0$.  Insert this in \eqref{eq:dual}.\end{proof}

\section{Sharp small-dimensional norms from spectral geometry}\label{sec:small}
The remaining challenge in dimensions three through five is not the duality formula, but an exact bound on Fourier spectra of sign functions.  We first classify four-bit spectra geometrically.  This classification has only eight intrinsic shapes and does not require a catalogue of sign tables.  In five bits, an apparently exceptional pairing of these shapes is ruled out by affine geometry.  A discrete interpolation argument then transfers the sharp endpoint inequality to every real exponent, without subdividing the exponent interval.

\begin{lemma}[Intrinsic four-bit Walsh shapes]\label{lem:fourshapes}
For every sign function $g:\F_2^4\to\{\pm1\}$ the multiset of its sixteen absolute, unnormalized Walsh coefficients belongs to exactly one of the following eight types.  Exponents in the right column denote multiplicities.
\[
\begin{array}{c|c|l}
\text{type}&t&\text{absolute Walsh spectrum}\\\hline
A&0&16^1,\,0^{15}\\
B&1&14^1,\,2^{15}\\
C&2&12^1,\,4^{7},\,0^{8}\\
D&3&10^1,\,6^{3},\,2^{12}\\
E&4\text{ (affine plane)}&8^4,\,0^{12}\\
F&4\text{ (simplex)}&8^2,\,4^{8},\,0^{6}\\
G&5&6^6,\,2^{10}\\
H&6&4^{16}.
\end{array}
\]
\end{lemma}
\paragraph{Why there are exactly eight shapes.}
The maximum coefficient is at least four by Parseval.  Multiplication by a character and a global sign moves a coefficient of maximal modulus to $0$ and makes it positive.  The resulting function equals $1-2\mathbf1_S$, with $|S|=t=(16-\max|\widehat g|)/2\le6$.  The value $t$ measures the distance from the nearest affine sign.
\begin{proof}
The character formula
\[
\widehat g(a)=16\mathbf1_{a=0}-2\sum_{x\in S}(-1)^{a\cdot x}
\]
determines the spectrum for $t\le3$, because sets of at most three distinct points are affinely independent.  A four-point set is either an affine plane or an affine independent simplex; the two alternatives give $E$ and $F$.  For $t=5$, the maximal modulus is six and all coefficients are $2\pmod4$, hence their moduli are either two or six.  If $n_2+n_6=16$, Parseval says $4n_2+36n_6=256$, which gives $n_2=10$, $n_6=6$.  For $t=6$ every modulus is at most four; Parseval forces all sixteen moduli to equal four.  These possibilities exhaust all $t\in\{0,\dots,6\}$.
\end{proof}

\begin{lemma}[Support-overlap principle]\label{lem:overlap}
For nonnegative vectors $x,y$ indexed by a set of $n$ positions, let $L_x=\sum_i x_i$, let $s_x$ be the number of positive entries, and let $a_x$ be the least positive entry (and similarly for $y$). If both vectors are nonzero, then
\begin{equation}\label{eq:overlap}
 \sum_i\max(x_i,y_i)
 \le L_x+L_y-\min(a_x,a_y)\,(s_x+s_y-n)_+,
 \qquad r_+:=\max(r,0).
\end{equation}
\end{lemma}
\paragraph{Why one inequality replaces all pairwise comparisons.}
We need not sort every pair of spectral shapes. Two supports occupying $s_x$ and $s_y$ positions of an $n$-point space must overlap in at least $(s_x+s_y-n)_+$ positions; each overlap contributes a definite amount to the smaller modulus. The numerical information needed from any four-bit shape is therefore just its total mass, support size, and smallest positive modulus.
\begin{proof}
The identity $\max(x_i,y_i)=x_i+y_i-\min(x_i,y_i)$ gives the left side as $L_x+L_y-\sum_i\min(x_i,y_i)$. At every common positive position, $\min(x_i,y_i)\ge\min(a_x,a_y)$; inclusion--exclusion gives the stated number of common positions.
\end{proof}

\begin{lemma}[Sharp five-bit spectral $\ell^1$ inequality]\label{lem:l1five}
Every sign function $s:\F_2^5\to\{\pm1\}$ satisfies
\[
 \boxed{\sum_{a\in\F_2^5}|\widehat s(a)|\le160.}
\]
The constant is attained.
\end{lemma}
\paragraph{Why the number 160 appears.}
Cut the five-dimensional cube into two four-dimensional faces.  Their spectra have fixed squared energy $256$, and a five-bit Walsh coefficient is their sum or difference.  The $\ell^1$ problem is therefore a geometric overlap problem for two of the eight four-bit shapes.  The only apparent improvement over $160$ asks for an impossible overlap of two six-point affine configurations.
\begin{proof}
Let $u,v$ be the four-bit Walsh transforms of the two faces.  The Walsh recursion and $|x+y|+|x-y|=2\max(|x|,|y|)$ give
\begin{equation}\label{eq:twofaces}
 \|\widehat s\|_1=2\sum_{a\in\F_2^4}\max\{|u(a)|,|v(a)|\}.
\end{equation}
We prove that the sum on the right is at most $80$.

For type $A$ on one face, the sum is at most $16+\|v\|_1\le16+\sqrt{16\cdot256}=80$.  For type $B$, its entries are at least two and its $\ell^1$ norm is $44$; the elementary inequality $(y-a)_+\le y^2/(4a)$ for $a>0$ gives an upper bound $44+256/8=76$.  For the flat type $H$, the inequality $(y-4)_+\le y^2/16$, equivalent to $(y-8)^2\ge0$ when $y\ge4$, yields the upper bound $64+256/16=80$.

For the remaining types $C,D,E,F,G$, the invariant triples $(L,s,a)$ (total absolute mass, support size, least nonzero modulus) are, in that order,
\[
 (40,8,4),\quad(52,16,2),\quad(32,4,8),\quad(48,10,4),\quad(56,16,2).
\]
Apply Lemma~\ref{lem:overlap} with $n=16$. Instead of comparing every pair separately, group the shapes by their support geometry.

If one face is of type $E$, its total mass is $32$. With any other type among $C,E,F$, the two total masses already sum to at most $80$. With $D$ or $G$, all entries of the other spectrum are at least $2$, so the four nonzero entries of $E$ contribute at least $8$ to the overlap. Thus the sum of maxima is at most $32+56-8=80$.

If one face is of type $C$, the pairing with $C$ or $E$ is again bounded by the sum of the masses. Against $D$ or $G$, the eight positive entries of $C$ overlap entries of modulus at least $2$, giving $40+56-8\cdot2=80$ as an upper bound. Against $F$, their supports of sizes $8$ and $10$ share at least two positions, each of modulus at least $4$ in both spectra; the resulting bound is $40+48-2\cdot4=80$.

It remains to combine types $D,F,G$. Two faces from $\{D,G\}$ are nonzero in every position and have moduli at least $2$, so their overlap is at least $16\cdot2$, giving $56+56-32=80$. Pairing $D$ with $F$ gives at least $10\cdot2$ overlap and hence at most $52+48-20=80$. Pairing $F$ with itself forces at least $10+10-16=4$ common positions of modulus at least $4$, giving at most $48+48-16=80$.

The \emph{only} pairing not settled by the universal support estimate is $F$--$G$: it gives the preliminary bound $48+56-20=84$. Its additional overlap is forced by affine geometry, not by checking further numerical cases.

Choose affine coordinates on the four-bit frequency space in which the type-$F$ face comes from a sign negative at the simplex $\{0,e_1,e_2,e_3\}$.  Its six zero Walsh positions are
\[
 Z=\{(110,d),(101,d),(011,d):d\in\F_2\};
\]
this is a union of three parallel pairs.  Any five points of $Z$ contain two complete parallel pairs and hence an affine parallelogram.

For a type-$G$ face, move a modulus-six coefficient to zero and make it positive.  The negative set now has five points.  It must affinely span $\F_2^4$: otherwise all five would lie in one affine hyperplane of size eight, and multiplying by the character negative on that hyperplane would leave only three negative signs and produce a coefficient of modulus ten, contrary to the maximal modulus six.  Thus, in suitable affine coordinates, the negative set is $\{0,e_1,e_2,e_3,e_4\}$.  Character summation then shows that the six frequency positions $S_6$ of modulus six are
\[
 S_6=\{0,e_1,e_2,e_3,e_4,e_1+e_2+e_3+e_4\}.
\]
These six points have no proper affine dependence: the only affine dependence uses all six points.  In particular, $S_6$ contains no affine parallelogram.  Both the presence of a parallelogram in each five-point subset of $Z$
and its absence in $S_6$ are invariant under affine changes of the
frequency coordinates. Although the displayed normalizations for the
two faces may differ, their intersection in the original common frequency
space therefore satisfies $|S_6\cap Z|\le4$.

The type-$F$ spectrum is nonzero on ten positions, where its moduli are at least four.  On each of them the minimum with a type-$G$ coefficient contributes at least two, and at each of the at least two positions that also belong to $S_6$ the contribution increases by at least two.  Hence
\[
 \sum_a\min(|u(a)|,|v(a)|)\ge 10\cdot2+2\cdot2=24.
\]
The two full four-bit $\ell^1$ norms are $48$ and $56$, so their sum of coordinatewise maxima is no more than $48+56-24=80$.  Equation~\eqref{eq:twofaces} proves the claimed bound.  Attainment follows from the explicit construction in the proof of Theorem~\ref{thm:smallanalytic} below.
\end{proof}

\begin{lemma}[Continuous powers from the sharp integer bound]\label{lem:powfive}
For any five-bit sign $s$ and $1\le q\le2$,
\begin{equation}\label{eq:allq}
 \boxed{\sum_{a\in\F_2^5}|\widehat s(a)|^q\le16\cdot4^q+12\cdot8^q.}
\end{equation}
\end{lemma}
\paragraph{Why there is no exponent-by-exponent proof.}
Every five-bit Walsh coefficient is congruent to the same number modulo four, and Parseval fixes the total squared energy at $1024$.  The sharp $\ell^1$ bound fixes a second moment-like constraint.  Between adjacent allowed coefficient sizes, concavity supplies a single quadratic upper interpolation for the \emph{whole continuum} $1<q<2$.
\begin{proof}
Put $z_a=|\widehat s(a)|$.  Writing $s=1-2\mathbf1_T$ shows that all Walsh coefficients are congruent to $-2|T|\pmod4$.  Moreover, Lemma~\ref{lem:l1five} and Parseval give
\[
 \sum_a z_a\le160,\qquad \sum_a z_a^2=1024.
\]
At the endpoints $q=1,2$ these are the desired bounds, so assume $1<q<2$.

If every $z_a$ is divisible by four, set
\[
 \alpha=2\cdot4^{q-1}-8^{q-1}\ge0,\qquad
 \beta=\frac{8^{q-1}-4^{q-1}}4\ge0.
\]
Since $t\mapsto t^{q-1}$ is concave, its secant line through $4,8$ lies above its graph at all positive multiples of four \emph{outside} $(4,8)$.  Multiplying by $t$ also covers $t=0$, and yields $t^q\le\alpha t+\beta t^2$ for every allowed modulus.  Therefore
\[
 \sum_a z_a^q\le160\alpha+1024\beta=16\cdot4^q+12\cdot8^q.
\]

If every $z_a$ is two modulo four, let $Q_q(t)=A+Bt+Ct^2$ be the quadratic interpolant of $t^q$ at $t=2,6,10$.  The negative third derivative of $t^q$ shows by the Lagrange remainder formula that
\[
 t^q\le Q_q(t)\quad(t=2,6,10,14,18,\dots).
\]
At the interpolation nodes the remainder vanishes; for all subsequent
values $t\ge10$ in this congruence class,
$(t-2)(t-6)(t-10)\ge0$, and the third derivative of $t^q$
is nonpositive on $(0,\infty)$. Hence the displayed interpolation
bound holds. Its linear coefficient is
\[
 B=\frac{3\cdot6^q-2\cdot2^q-10^q}{4}>0.
\]
To see the sign, the convex function $h(q)=(5/3)^q+2(1/3)^q$ is $7/3<3$ at $q=1$ and equals $3$ at $q=2$, so $h(q)<3$ in between.  We may therefore use $\sum z_a\le160$ in the interpolating quadratic:
\[
 \sum_a z_a^q\le32A+160B+1024C=12\cdot2^q+16\cdot6^q+4\cdot10^q=:U(q).
\]
Write $f(x)=x^q$ and $\Delta_2f(x)=f(x+2)-f(x)$.  A direct grouping of the six powers gives the exact identity
\[
 \begin{split}
 &(16\cdot4^q+12\cdot8^q)-U(q)\\
 &\hspace{2em}=-4\bigl(\Delta_2^3 f(0)+\Delta_2^3 f(4)\bigr)>0.
 \end{split}
\]
For $1<q<2$, the second derivative $f''(x)=q(q-1)x^{q-2}$ is positive, strictly decreasing, and locally integrable at the origin.  Hence, for every $x\ge0$,
\[
 \Delta_2^2f(x)=\int_0^2\!\int_0^2 f''(x+u+v)\,du\,dv
\]
is strictly decreasing in $x$.  Therefore $\Delta_2^3f(x)=\Delta_2^2f(x+2)-\Delta_2^2f(x)<0$ for every $x\ge0$, including $x=0$.  This proves the assertion for either congruence class and for all real $q\in[1,2]$.
\end{proof}

\begin{theorem}[Sharp analytic punctured norm in five bits]\label{thm:smallanalytic}
For every $2\le p\le\infty$, with conjugate exponent $q=p/(p-1)$,
\[
 \boxed{\Lambda_{5,p}=\frac{32^{1/p-1}}2
 \bigl(16\cdot4^q+12\cdot8^q\bigr)^{1/q}.}
\]
The constant is a consequence of the sharp spectral overlap inequality and the discrete-congruence interpolation lemma.
\end{theorem}
\paragraph{Why equality is attained.}
The upper estimate from Lemma~\ref{lem:powfive} is sharp because a simple four-bit plane and a four-bit simplex can be placed so that the Fourier support of the plane sits precisely inside four zero coefficients of the simplex.  Walsh recursion then produces twelve coefficients of modulus eight and sixteen of modulus four.
\begin{proof}
For $a,b,c,d\in\F_2$, choose
\[
 g_0(a,b,c,d)=(-1)^{d(b+c)+a+b},\qquad
 g_1(a,b,c,d)=(-1)^{(1+d)(1+ab+ac+bc)}.
\]
The first transform has modulus eight on the four-point affine frequency plane
$e_a+e_b+\operatorname{span}\{e_d,e_b+e_c\}$ and vanishes elsewhere.  The second sign is negative exactly on $\{0,e_a,e_b,e_c\}$, so its spectrum has moduli $8^2,4^8,0^6$; its six zeros are the frequencies whose first three coordinates have Hamming weight two, with arbitrary fourth coordinate.  Thus the support of $\widehat g_0$ is contained in the zero set of $\widehat g_1$.

Concatenate $g_0$ and $g_1$ along a fifth bit.  The new Walsh coefficient pairs are $\widehat g_0\pm\widehat g_1$, with absolute multiplicities exactly $0^4,4^{16},8^{12}$.  One of the four zeros is at a nonzero frequency.  Multiplication by its character moves that zero to the DC coordinate without changing the absolute spectrum.  Hence the punctured Walsh norm attains the full upper bound in Lemma~\ref{lem:powfive}.  The duality formula \eqref{eq:dual} now proves the theorem.
\end{proof}

\begin{proposition}[Three and four bits, analytically]\label{prop:small34}
For $2\le p\le\infty$ and $q=p/(p-1)$,
\begin{align*}
 \Lambda_{3,p}&=\frac{8^{1/p-1}}2
 \bigl[\max\{4\cdot4^q,\;6\cdot2^q+6^q\}\bigr]^{1/q},\\
 \Lambda_{4,p}&=\frac{16^{1/p-1}}2
 \bigl[\max\{8\cdot4^q+2\cdot8^q,\;9\cdot2^q+6\cdot6^q,\;15\cdot4^q\}\bigr]^{1/q}.
\end{align*}
\end{proposition}
\paragraph{Why no separate search is needed.}
The same nearest-affine classification immediately gives the three-bit spectra and all eight four-bit spectra.  An affine modulation may move a smallest absolute coefficient to zero, which maximizes the punctured norm without changing the full spectrum.  Concavity of the power of the squared modulus then removes redundant candidate profiles.
\begin{proof}
In three bits, Parseval ensures a coefficient of modulus at least four, so after moving it to zero frequency the sign differs from a constant in at most two positions.  The resulting full absolute spectra are $8^1,0^7$; $6^1,2^7$; and $4^4,0^4$.  Dropping a smallest modulus gives candidates $8^q$, $6^q+6\cdot2^q$, $4\cdot4^q$.  The first is bounded by the third for $q\le2$.

For four bits, start from the eight types in Lemma~\ref{lem:fourshapes}, dropping one smallest modulus from each.  Type $A$ (one coefficient of modulus sixteen) and type $C$ (one twelve and seven fours) have squared punctured spectra that majorize that of type $F$ (two eights and eight fours).  Type $B$ (one fourteen and fourteen twos) majorizes type $G$ (six sixes and nine twos).  For $1\le q\le2$, concavity of $x^{q/2}$ converts these majorizations into upper bounds on the $q$-power sums.  Type $D$ is also dominated by $G$, because
$3\cdot6^q\ge2\cdot2^q+10^q$, the inequality established in Lemma~\ref{lem:powfive}.  Type $E$ is dominated by $F$, since $4\cdot8^q\le2\cdot8^q+8\cdot4^q$ for $q\le2$.  The only remaining candidates are $F,G,H$, with the three terms displayed.  Each intrinsic type is realized by a four-bit sign, and modulation moves a minimum coefficient to DC; therefore the maximum of the three candidates is exactly attained.
\end{proof}

\begin{corollary}[Unified exact profiles through five bits]\label{cor:profiles}
For $2\le p\le\infty$, $q=p/(p-1)$, and $1\le m\le5$,
\[
 \Lambda_{m,p}=\frac{2^{m(1/p-1)}}2\,\Phi_m(q)^{1/q},
\]
where
\[
\begin{array}{c|l}
 m&\Phi_m(q)\\\hline
1&2^q,\\
2&\max\{4^q,3\cdot2^q\},\\
3&\max\{4\cdot4^q,6^q+6\cdot2^q\},\\
4&\max\{2\cdot8^q+8\cdot4^q,6\cdot6^q+9\cdot2^q,15\cdot4^q\},\\
5&16\cdot4^q+12\cdot8^q.
\end{array}
\]
For $1\le p\le2$ and arbitrary $m$, Proposition~\ref{prop:lowp} gives $\Lambda_{m,p}=2^{m/p-1}$.
\end{corollary}
\begin{proof}
Combine Theorem~\ref{thm:smallanalytic}, Proposition~\ref{prop:small34}, the one- and two-bit calculation below, and Proposition~\ref{prop:lowp}.
\end{proof}

\begin{remark}[One and two bits]
The smallest groups require no classification table.  The two Walsh signs on $\F_2$ have one nonzero coefficient of modulus two, so $\Lambda_{1,p}=2^{1/p-1}$.  On $\F_2^2$ the only absolute Walsh profiles are $(4,0,0,0)$ and $(2,2,2,2)$ up to character modulation.  Therefore, for $p\ge2$,
\[
 \Lambda_{2,p}=\frac{4^{1/p-1}}2\max\{4,\,3^{1/q}\,2\},
 \qquad q=p/(p-1).
\]
For $1\le p\le2$ these and all other dimensions are already covered by Proposition~\ref{prop:lowp}.
For the dependence-restricted class $Q=P_1\otimes P_2$, both one-coordinate
Fourier differences vanish, so only the joint Fourier coefficient remains.
The sharp subclass ratio is exactly $2^{2/p-1}$, attained by any
nonindependent binary coupling. This is strictly below the unrestricted
$\Lambda_{2,p}$ when
$\displaystyle p>\frac{\log_2 3}{\log_2 3-1}\approx2.709511$.
In three bits the two active branches of Corollary~\ref{cor:profiles}
switch at $p\approx3.244949$. In four bits the envelope switches at
$p\approx2.185377$ and $p\approx2.266138$. These decimals identify
crossings of the exact displayed power sums; they do not define the
mathematical thresholds.
\end{remark}

\begin{remark}[Research frontier]
The exact odd-dimensional five-bit theorem is a small-dimensional theorem, not a classification of all higher-dimensional optimizers.  Determining all sharp constants beyond the dimensions established here, and extending the structural description via Reed--Muller or association-scheme methods, remains open.
\end{remark}

\section{What is true in every even dimension}
Exact five-bit formulas do not decide the open dimensions.  A more natural question is whether the known bent constructions nevertheless approximate the optimal norm \emph{uniformly over the entire exponent range}.  Here the ordinary Parseval estimate and a bent sign provide a strikingly tight pair of bounds.

\begin{theorem}[Uniform even-dimensional Walsh bound]\label{thm:uniform}
Let $m\ge2$ be even, $N=2^m$, and $2\le p\le\infty$.  Then
\begin{equation}\label{eq:uniform}
\boxed{\displaystyle
 \frac{\sqrt N}{2}\left(1-\frac1N\right)^{1-1/p}
 \ \le\ \Lambda_{m,p}\ \le\ 
 \frac{\sqrt N}{2}\left(1-\frac1N\right)^{1/2-1/p}.}
\end{equation}
In particular the ratio of the upper bound to the bent lower bound is
\begin{equation}\label{eq:gap}
 \boxed{\left(1-\frac1N\right)^{-1/2}=1+\frac{1}{2N}+O(N^{-2}),}
\end{equation}
uniformly for $2\le p\le\infty$.  For $m=6$ see Theorem~\ref{thm:sixbit-ray}; no exact optimizer classification for $m=6$ on the whole range, or for even $m\ge8$, is asserted.
\end{theorem}
\paragraph{Why these are the natural constants.}
Parseval fixes the squared total Fourier energy at $N^2$ for any sign function.  After removing DC, that energy has at most $N-1$ coordinates.  H\"older measures the largest possible $\ell^q$ norm of a vector with that energy.  A nondegenerate quadratic bent sign, by contrast, has exactly $\sqrt N$ at every coordinate, so deleting DC loses exactly one out of $N$ equal contributions.  The ratio in \eqref{eq:gap} is nothing more than this unavoidable one-coordinate loss.
\begin{proof}
Let $q\in[1,2]$ be conjugate to $p$.  By Parseval, $\sum_{a\ne0}|\widehat s(a)|^2\le N^2$, and by H\"older,
\[
 \|\widehat s|_{a\ne0}\|_q\le (N-1)^{1/q-1/2}N.
\]
Formula \eqref{eq:dual} yields the upper bound.  Since $m$ is even, a nondegenerate quadratic sign
$s(x)=(-1)^{x_1x_2+\cdots+x_{m-1}x_m}$ has $|\widehat s(a)|=\sqrt N$ at every $a$.  Substituting its $N-1$ nontrivial coefficients in \eqref{eq:dual} yields
$\Lambda_{m,p}\ge\tfrac12 N^{1/p-1}(N-1)^{1/q}\sqrt N$.  Using $1/q=1-1/p$ gives \eqref{eq:uniform}; division gives \eqref{eq:gap}.\end{proof}

\begin{remark}
For $m=4$ the bent lower bound agrees with the exact profile for all
$p\ge2.266138\ldots$ (the crossing of the explicit $G$ and $H$ power sums
in Proposition~\ref{prop:small34}); the decimal is indicative, not an
independent definition of the transition.  The bound does \emph{not} prove that a bent function maximizes \eqref{eq:dual} for all $m\ge6$: an unknown sign spectrum might still lie strictly between the bounds.  Nor is it an asymptotic statement for odd $m$.  A corresponding sharp classification in larger dimensions is not proved here.
\end{remark}

\begin{corollary}[Propagation of the five-bit construction to odd dimensions]\label{cor:oddprop}
For each integer $k\ge0$ and $2\le p\le\infty$,
\[
 \Lambda_{5+2k,p}\ge2^k\Lambda_{5,p}.
\]
The bound is attained as an equality for $p=2$, but no claim of global sharpness for $p>2$ in odd dimensions greater than five is made.
\end{corollary}
\paragraph{Why the factor is exactly $2^k$.}
The five-bit extremizer has zero DC coefficient.  Tensoring it with a quadratic bent sign on $2k$ bits multiplies every absolute Fourier coefficient by $2^k$ and repeats it $4^k$ times.  The normalization in the dual formula then cancels all but the single factor $2^k$.
\begin{proof}
Let $s_5$ be the balanced sharp five-bit sign of Theorem~\ref{thm:smallanalytic} and let $b$ be a bent sign on $\F_2^{2k}$, so that $|\widehat b|\equiv2^k$.  Their tensor product has zero DC and satisfies
\[
 \|\widehat{s_5\otimes b}\|_q=2^{k+2k/q}\|\widehat{s_5}\|_q.
\]
Insert this in the exact duality formula for dimensions $5+2k$ and five; the ratio is $2^{2k(1/p-1)+k+2k/q}=2^k$, because $1/p+1/q=1$.  For $p=2$ the general low-exponent identity makes this bound exact.
\end{proof}

\begin{theorem}[A sharp six-bit bent ray and a non-bent obstruction]\label{thm:sixbit-ray}
Let $q=p/(p-1)$ for $2\le p\le\infty$. Define $q_*$ as the
unique root in $(1,2)$ of
\[
 490^{2-q}4096^{q-1}=63\cdot8^q,
 \qquad p_*:=\frac{q_*}{q_*-1}=2.5590297\ldots.
\]
Then for every $p\ge p_*$,
\[
 \boxed{\Lambda_{6,p}=4(63/64)^{1-1/p}.}
\]
Define $q_0$ as the unique root in $(1,2)$ of
$35\cdot6^q+28\cdot10^q=63\cdot8^q$ and
$p_0=q_0/(q_0-1)=2.1269266\ldots$.  For $2\le p<p_0$ the bent
lower bound in Theorem~\ref{thm:uniform} is strictly suboptimal.
No claim is made about the intervening range $p_0\le p<p_*$.
\end{theorem}
\paragraph{The mechanism behind the threshold.}
Parseval fixes the Walsh energy of any Boolean sign, but it does not
fix how concentrated the coefficients are.  In six bits the parity of
the negative support fixes the Walsh coefficients modulo $4$, and the
autocorrelations are then fixed modulo $8$.  These congruences force
every non-bent sign to lose at least $14$ units of punctured $\ell^1$
norm against a bent sign, and the loss is attained by a bent sign with
one value flipped.  Interpolating that deficit with the fixed energy
proves bent optimality on an entire interval, while the same flipped
sign gives an analytic obstruction below it.
\begin{proof}
For a sign $s$ on $\F_2^6$ write $W(a)=\widehat s(a)$,
$T=\{x:s(x)=-1\}$ and $\Delta(v)=\sum_xs(x)s(x+v)$.  Parseval gives
$\sum_aW(a)^2=4096$; since $\widehat\Delta=W^2$, also
$\sum_v\Delta(v)=W(0)^2$ and $\sum_v\Delta(v)^2=\frac1{64}\sum_aW(a)^4$.
Multiplying $s$ by a character permutes the coefficients, so we can
puncture a coefficient of smallest absolute value.  Since
$W(a)=\sum_x\chi_a(x)-2\sum_{x\in T}\chi_a(x)$ and
$\sum_{x\in T}\chi_a(x)\equiv|T|\pmod2$, every coefficient satisfies
$W(a)\equiv2|T|\pmod4$.  The product
$s(x)s(x+v)$ equals $-1$ exactly when precisely one of $x,x+v$ lies in $T$, and
$x\mapsto x+v$ pairs the points of $T\cap(T+v)$; hence
\begin{equation}\label{eq:autocorr8}
 \Delta(v)=64-4|T|+4|T\cap(T+v)|\equiv64-4|T|\pmod8\qquad(v\ne0).
\end{equation}
We first prove that every non-bent sign has punctured $\ell^1$ norm
at most $490$.

\emph{Odd $|T|$.} All $w_a=|W(a)|/2$ are odd and $\sum_aw_a^2=1024$.
Since $(w_a-4)^2\ge1$, we get $\sum_aw_a\le248$, with equality only
when every $w_a\in\{3,5\}$, that is, for the spectrum
$\{6^{36},10^{28}\}$, whose punctured norm is $496-6=490$.  Otherwise
$\sum_aw_a$, a sum of $64$ odd integers, is even and at most $246$;
puncturing a modulus at least $2$ leaves at most $490$.

\emph{Even $|T|$.} Write $|W(a)|=4k_a$, so that $\sum_ak_a^2=256$, and
$\Delta(v)=8e_v$ for $v\ne0$ by~\eqref{eq:autocorr8}.  Then
$\sum_{v\ne0}e_v=(W(0)^2-64)/8$ is even, while
$\sum_{v\ne0}e_v^2=(\sum_ak_a^4-1024)/16$.  Since $e_v^2\equiv e_v
\pmod2$,
\begin{equation}\label{eq:k4cong}
 \sum_ak_a^4\equiv0\pmod{32};\qquad\text{in particular}\quad
 \#\{a:k_a\text{ odd}\}\equiv0\pmod{16}.
\end{equation}
We now rule out non-bent signs whose punctured $\ell^1$ norm might
exceed $490$, without enumerating admissible spectra.  Put
$S=\sum_a k_a$.  Since $\sum_a k_a^2=256$, parity gives $S\equiv0\pmod2$.
Cauchy--Schwarz yields $S\le128$, with equality only when all $k_a=2$,
that is, when $s$ is bent.  Define the integer deviations
$d_a=k_a-2\ge-2$.  Parseval becomes the pair of identities
\begin{equation}\label{eq:sixbit-deviation}
 \sum_a d_a=S-128,\qquad \sum_a d_a^2=4(128-S).
\end{equation}
Because each odd $k_a$ makes $d_a$ odd,
\eqref{eq:k4cong} implies that the number of odd $d_a$ is a multiple
of $16$.  For non-bent $s$, if $S\ge124$ then $S$ is either $126$ or
$124$.

If $S=126$, the squared deviations total $8$, so at most eight $d_a$
can be odd.  There are therefore no odd deviations.  Exactly two
$d_a$ must then be $+2$ or $-2$, the rest zero.  Their sum is one
of $-4,0,4$, contrary to $\sum_a d_a=-2$.

If $S=124$, the squared deviations total $16$.  The count of odd
$d_a$ is either zero or sixteen.  In the latter case precisely sixteen
deviations are $+1$ or $-1$ and all others vanish, since the square
budget is exhausted; the sum $-4$ forces ten of them to be
$-1$ and six to be $+1$.  Consequently the $k$-multiset is
$\{1^{10},2^{48},3^6\}$ and
$\sum_a k_a^4=10+48\cdot16+6\cdot81=1264\not\equiv0\pmod{32}$,
contradicting~\eqref{eq:k4cong}.  If all deviations are even, the
square budget $16$ allows either one deviation of magnitude $4$ or
four of magnitude $2$.  The first would have sum $+4$ (negative
$-4$ is forbidden by $d_a\ge-2$), whereas the prescribed sum is
$-4$.  In the second, three deviations are $-2$ and one is $+2$.
Thus the sole remaining absolute Walsh spectrum is
$\{0^3,8^{60},16\}$.

For this spectrum, Walsh inversion of the autocorrelation gives, at
any $v\ne0$,
\[
 \Delta(v)=3\chi_{a_1}(v)-
     \sum_{a:\,W(a)=0}\chi_a(v),
\]
where $|W(a_1)|=16$.  The right-hand side has modulus at most $6$,
but~\eqref{eq:autocorr8} makes $\Delta(v)$ a multiple of $8$.
It must therefore vanish for all $v\ne0$.  Walsh inversion then
forces $W(a)^2=64$ for every $a$, contradicting the three zeros.
Hence $S\le122$ for every non-bent sign of even $|T|$; its punctured
$\ell^1$ norm is at most $4S\le488$.  Combined with the odd-$|T|$
case, the exact non-bent upper bound is $490$, attained by a bent
sign with one value flipped.

For every non-bent $s$ and $1\le q\le2$, interpolation between the
punctured $\ell^1$ and $\ell^2$ norms and Parseval now give
\[
 \sum_{a\ne a_{\min}}|W(a)|^q
 \le490^{2-q}4096^{q-1}
 \le63\cdot8^q\quad(q\le q_*),
\]
because the logarithm of the ratio of the last two expressions is affine in $q$,
equals $\log(490/504)<0$ at $q=1$ and vanishes at $q_*$.
A bent sign attains the right-hand side, so exact duality
(Lemma~\ref{lem:dual}) proves the formula for $p\ge p_*$.

For the lower-exponent obstruction choose the \emph{symmetric} sign
$s(x)=-1$ precisely at Hamming weights $2$ and $3$ of $x\in\F_2^6$.
It is the bent sign $(-1)^{\sigma_2(x)}$, negative at weights $2,3,6$,
with the single point $111111$ flipped; flipping one point of any bent
sign changes every coefficient by $\pm2$, so the spectrum is always
$\{6^{36},10^{28}\}$.  Explicitly, for a frequency $a$ of weight $j$,
\[
 W(a)=64\mathbf1_{j=0}
  -2\sum_{w=2}^3\sum_{i=0}^{w}(-1)^i
       \binom ji\binom{6-j}{w-i}
\]
(the Krawtchouk transform) yields, for $j=0,1,\ldots,6$,
the absolute values $6,10,10,6,6,10,10$.  Therefore the full spectrum
has $36$ coefficients of modulus $6$ and $28$ of modulus $10$;
its DC coefficient has modulus $6$. The punctured $q$-sum is exactly
$35\cdot6^q+28\cdot10^q$.
Its difference from $63\cdot8^q$, divided by $8^q$, is the strictly
convex function
$35(3/4)^q+28(5/4)^q-63$, which vanishes at $q=0$, is negative at
$q=1$ and positive at $q=2$.  Hence it has a unique root $q_0$ in
$(1,2)$ and is positive for all $q>q_0$, so the non-bent sign strictly
beats the bent profile when $2\le p<p_0$.
\end{proof}

\section{Signed frequencies, exact labels, and robustness}
The previous section considers only a \emph{scalar norm} of a Walsh spectrum.  The next question is different: if a bent sign has been translated and possibly negated, which labelled signed coefficients identify that orbit member?  The magnitude spectrum is useless for this purpose because every member has exactly the same flat magnitudes.

Fix even $m\ge2$ and the bent template $s$ above.  Consider
\[
 \calO=\{s_{u,t}(x)=(-1)^u s(x+t):u\in\F_2,\ t\in\F_2^m\}.
\]
The nondegeneracy of its quadratic form implies that $|\calO|=2^{m+1}$.  The translation identity gives the \emph{observable signed ratios}
\begin{equation}\label{eq:ratios}
 r_a(u,t)=\frac{\widehat{s_{u,t}}(a)}{\widehat s(a)}=(-1)^{u+a\cdot t}.
\end{equation}
For a set $A\subseteq\F_2^m$ of selected frequencies, let $B_A$ be the $|A|\times(m+1)$ binary matrix with row $(1,a)$ for $a\in A$, and define
\[
 d(A)=\min_{z\in\F_2^{m+1}\setminus\{0\}}\wt(B_Az).
\]
If $B_A$ is not full-rank, this minimum is $0$.  We work with binary sign errors, not arbitrary stochastic error models.

\begin{theorem}[Sharp observation and robustness law on the bent orbit]\label{thm:code}
For any frequency set $A\subseteq\F_2^m$ of cardinality $k$, the following hold.
\begin{enumerate}
\item The signed-ratio map $(u,t)\mapsto (r_a(u,t))_{a\in A}$ has exactly $2^{m+1-\rank B_A}$ orbit labels in each nonempty fibre.  It recovers every orbit label if and only if $\rank B_A=m+1$, or equivalently $A$ affinely spans $\F_2^m$.  The minimum size is $m+1$; every affinely independent set of that size works.
\item If $\rank B_A=m+1$, the resulting sign code has minimum Hamming distance $d(A)$.  Consequently up to $\lfloor(d(A)-1)/2\rfloor$ arbitrary sign-bit errors and up to $d(A)-1$ erasures are uniquely correctable.  These thresholds are sharp in the usual worst-case coding sense.
\item The minimum Euclidean separation between \emph{unnormalized} sampled Walsh vectors from distinct orbit members is $2\sqrt{N\,d(A)}$.  Nearest-neighbour recovery under additive Euclidean noise is guaranteed whenever $\|e\|_2<\sqrt{N\,d(A)}$, and the radius is sharp in the strict-radius worst-case sense: the midpoint
of two nearest distinct sampled vectors is at distance exactly
$\sqrt{N\,d(A)}$ from both.
\item For the full set $A=\F_2^m$, the sign code is exactly the binary first-order Reed--Muller evaluation code $\mathrm{RM}(1,m)$, with parameters $[2^m,m+1,2^{m-1}]$.  Thus it corrects $\lfloor(2^{m-1}-1)/2\rfloor$ sign errors and $2^{m-1}-1$ erasures.  For a minimal $(m+1)$-frequency set, by contrast, $d(A)=1$: it carries no redundant error correction.
\end{enumerate}
\end{theorem}
\paragraph{Why rank is the right invariant.}
One global sign bit and $m$ translation bits enter the measured signs as an \emph{affine linear function of frequency}.  The number of invisible labels is therefore the kernel size of a matrix, not an artifact of an arbitrarily selected Walsh basis.  For noise, every differing sign flips a Fourier coefficient of magnitude exactly $\sqrt N$, which turns Hamming distance into an exact Euclidean distance.
\begin{proof}
Write $(-1)^u$ for the global sign.  Formula \eqref{eq:ratios} says that the measured sign vector is the binary word $B_Az$, $z=(u,t)$.  Its image has dimension $\rank B_A$ and every fibre has cardinality $2^{m+1-\rank B_A}$ by rank--nullity.  The orbit has size $2^{m+1}$: if $(-1)^us(x+t)=s(x)$ for every $x$, then the derivative of the nondegenerate quadratic form in direction $t$ is the constant $u$, which forces $t=0$ and then $u=0$.  Full rank is equivalent to affine spanning of the selected frequencies; a set of size $m+1$ has full rank precisely when it is affinely independent, for example $A=\{0,e_1,\ldots,e_m\}$.  If the DC frequency is forbidden and $m\ge2$, one may instead take
\[
 A=\{e_1,e_2,e_1+e_2,e_1+e_3,\ldots,e_1+e_m\};
\]
relative to the base point $e_1$, its difference vectors form a basis.  The Hamming distance between two different labels is the weight of their difference word $B_A(z-z')$, so the minimum is exactly $d(A)$.  Disjoint Hamming balls of radius $\lfloor(d(A)-1)/2\rfloor$ give correction; the standard midpoint and support arguments show the worst-case thresholds cannot be improved.

Every $\widehat{s_{u,t}}(a)$ equals either $+\sqrt N$ or $-\sqrt N$ with a known template-dependent sign.  Thus two such coefficient vectors differing at $w$ selected frequencies are at Euclidean distance $2\sqrt{Nw}$.  The minimum over pairs is $2\sqrt{Nd(A)}$.  Balls of half that separation are disjoint; their two-point midpoint shows sharpness.  Finally, over the entire group, a nonzero affine Boolean function $a\mapsto u+a\cdot t$ has weight $N/2$ if $t\ne0$, or $N$ if $t=0,u=1$.  This is the standard $\mathrm{RM}(1,m)$ code; $N/2$ is its minimum distance.  The minimal full-rank set gives a bijection to all binary words of length $m+1$ and therefore distance $1$.\end{proof}

\begin{remark}[Scope and priority]
The rank and distance statements are standard affine-code facts~\cite{Abbe2021,MS,Assmus} presented here in the coordinates of the known bent orbit considered in this paper.  The contribution is their exact translation into labelled Fourier recovery and the explicit analogue-noise radius.  No new theorem about Reed--Muller codes, all bent functions, or unknown template identification is claimed.
\end{remark}

\section{The shared meaning and the remaining problem}
The same finite Fourier table admits two genuinely different compressions.  For the scalar $\Lambda_{m,p}$ query one optimizes an unlabelled absolute spectrum; its sign pattern may be discarded.  For the optimizer-identity query, the flat magnitudes are exactly constant on a $2^{m+1}$-point orbit, while signed observations encode an affine word.  Rank gives the minimum number of queries and code distance measures the price of robustness.  The two proofs are therefore connected by \emph{the observation chosen}, not by an artificial assertion that an $L^q$ extremizer automatically solves an identification problem.  This scalar-query problem also differs from the vector class-portrait recovery studied in the companion finite-group manuscript~\cite{P12}.

The remaining mathematical questions are therefore sharply separated: (i) exact $\Lambda_{m,p}$ beyond the settled cases, in particular $m=6$ for $p_0\le p<p_*$ (Theorem~\ref{thm:sixbit-ray}) and even $m\ge8$; (ii) a structural description of extremal punctured spectra by Reed--Muller or association-scheme data; (iii) sharpness of Corollary~\ref{cor:dependence} inside the nonlinear dependence subclass for $m\ge3$ (the $m=2$ case is computed here); and (iv) optimal signed-query designs when the bent template itself is unknown.  None is resolved by the present finite-dimensional formulas.

Statistical estimation is a different layer.  Confidence bands, missing-mask leakage, rational-parameter sample complexity, and adaptive selection of $p$ require an iid observation model and are assigned to a separate statistical companion.  The deterministic ranks, distances, and norm constants proved here do not by themselves yield sample-complexity guarantees.

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.

\end{document}